\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.29in,textheight=9.02in,centering,headsep=17pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage{color}
\definecolor{ink}{gray}{0}
\usepackage[pdfencoding=auto,bookmarksnumbered,colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Integral tensor lifts and lattice coverings with unit triangular bases},
 pdfauthor={Kevin Cui},pdfsubject={Mathematics},pdflang={en-US},
 pdfkeywords={integral lifts, matrix spaces, lattice coverings, matching polynomials}}
\makeatletter
\g@addto@macro\@setabstract{\vskip-11pt}
\makeatother
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\trp}{\mathsf T}
\newcommand{\dual}{-\mathsf T}
\newcommand{\g}{g_0}
\newcommand{\bb}{\mathbb B}
\newcommand{\cS}{\mathcal S}
\newcommand{\cD}{\mathcal D}
\newcommand{\cC}{\mathcal C}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Sym}{Sym}
\newcommand{\op}{\mathrm{op}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\title[Integral tensor lifts and lattice coverings]{Integral tensor lifts and lattice coverings\\ with unit triangular bases}
\author{Kevin Cui}
\date{December 28, 2026}
\begin{document}
\begin{abstract}
We minimize the largest absolute entry of a tuple of integer matrices
subject to prescribed residues modulo \(M\) and the rational cut
inequalities of the original tuple. At effective ranks \(a,b\) we take
the worst case over all dimensions and slice counts. The sharp
uniform asymptotic coefficient on the scale
\(M^3\sqrt{ab}(\sqrt a+\sqrt b)\) is \((2\pi e)^{-3/2}\).
The upper bound holds for every cut profile. A single block attains
the coefficient in the limit when both ranks and the modulus tend
to infinity and the ratio of the smaller rank to the larger tends to zero.
For squares the lower and upper coefficients differ by a factor
\(e^{1/4}\) in the large-modulus limit.
We prove that the upper coefficient is optimal for a class of
bounds obtained from covering radii and matching polynomials.
We also construct lattices that tile space by unit cubes and cover
it by Euclidean balls with polynomial covering density.
\end{abstract}
\maketitle
\markboth{Kevin Cui}{Integral tensor lifts and lattice coverings}

\section{Introduction}

Centering the entries of a matrix modulo five can increase its rank.
For instance, the outer product of \((1,2)^{\trp}\) with itself
has determinant zero, but replacing its last entry by \(-1\)
changes the determinant to \(-5\). For a tuple of matrices one
must also account for subspaces that all the matrices carry into
a common output space. How small can the entries be made while
preserving the resulting cut inequalities?

Let \(Z=(Z_s\colon E\to F)_s\) be a finite tuple of integer matrices
acting between rational coordinate spaces. We regard the slice
index as the third index of a tensor. A \emph{cut} is a pair
\((u,v)\) for which there are subspaces \(U\subseteq E\), \(V\subseteq F\)
such that
\[
 \codim U=u,\qquad \dim V=v,\qquad Z_sU\subseteq V\quad\text{for every }s.
\]
Write \(f_Z(c)=\min\{cu+v:(u,v)\text{ is a cut}\}\) for \(c>0\).
Its initial slope and terminal value are the effective ranks
\[
 a=\codim\bigcap_s\ker Z_s,\qquad b=\dim\sum_s\im Z_s .
\]
For integers \(M\ge2\) and \(a,b\ge1\) put
\begin{equation}\label{height}
 H_M(a,b)=\sup_Z\ \min\{\|Z'\|_\infty: Z'\equiv Z\pmod M,\ f_{Z'}\le f_Z\}.
\end{equation}
The minimum is over integral tuples of the same shape and
\(\|\cdot\|_\infty\) denotes the largest absolute entry.
The supremum ranges over tuples with effective ranks \(a,b\), with
no bound on the finite physical dimensions or the number of slices.
The comparison of cut functions is pointwise on \((0,\infty)\).

The order \(M^3\sqrt{ab(a+b)}\)
was obtained in \cite{Cui} by volume estimates and independent rounding. The questions here
concern the leading coefficient, its dependence on the aspect ratio,
and the extent to which rowwise rounding can improve it. Set
\[
 \mathcal N(a,b)=\sqrt{ab}(\sqrt a+\sqrt b),\qquad
 \g=\frac1{2\pi e},\qquad m=\min(a,b),\qquad r=\frac{m}{\max(a,b)}.
\]
Let \(S_M(a,b)\) denote \eqref{height} restricted to the single
block, that is, to \(f_Z(c)=\min(ca,b)\). For \(0<r\le1\) put
\begin{equation}\label{qdef}
 q(r)=\frac{\exp F(r)}{1+\sqrt r},\qquad
 F(r)=\frac{(1+r)^2\log(1+r)-r^2\log r}{4r}-\frac14 .
\end{equation}
We set \(F(0)=0\). All logarithms without a subscript are natural.

\begin{theorem}\label{main}
There is an absolute constant \(C\) such that for all sufficiently
large \(m\), uniformly in \(M\ge2\), the following bounds hold.
\begin{equation}\label{mainbound}
 (1-M^{-1})^3 q(r)\left(1-C\frac{\log m}{m}\right)
 \le \frac{S_M(a,b)}{\g^{3/2}M^3 \mathcal N(a,b)}
 \le \frac{H_M(a,b)}{\g^{3/2}M^3 \mathcal N(a,b)}
 \le 1+C\frac{\sqrt{\log m}}{m^{1/4}} .
\end{equation}
For \(S_M\) the upper error may be replaced by \(C(\log m)/m\).
The function \(q\) decreases strictly from \(1\) to \(e^{-1/4}\).
\end{theorem}

Consequently the coefficient \(\g^{3/2}\) is sharp when both
ranks are allowed to vary. More precisely,
\[
 \lim_{k\to\infty}\ \sup_{\substack{a,b\ge k\\M\ge2}}
 \frac{H_M(a,b)}{M^3 \mathcal N(a,b)}=\g^{3/2}.
\]
Indeed, along \emph{every} sequence with \(m,M\to\infty\) and
\(r\to0\), both normalized heights converge to this number.
At fixed modulus the factor \((1-1/M)^3\) remains in the lower
bound. Section~\ref{sec:modulus} explains its relation to a
continuous covering problem.

For \(a=b=n\), the bounds take the following form when
\(M=M(n)\to\infty\). With \(X_M=S_M\) or \(H_M\),
\begin{equation}\label{square}
 2e^{-1/4}\g^{3/2}\le
 \liminf_{n\to\infty}\frac{X_M(n,n)}{M^3n^{3/2}}
 \le \limsup_{n\to\infty}\frac{X_M(n,n)}{M^3n^{3/2}}
 \le 2\g^{3/2}.
\end{equation}
The outer constants are approximately \(0.02206708\) and \(0.02833469\).
Our bounds leave the existence of a square limit undecided.

\subsection*{Two geometric constraints}
The universal tuple of \cite{Cui} turns the problem into a choice
of representatives for two vectors and one matrix. All vector
representatives must work for every matrix. We choose a metric
at each end. One of the metrics must allow a change in a row of
the middle matrix without disturbing the rows already chosen.
This leads to the following restricted covering problem.

Let \(\bb_d\) be the Euclidean unit ball of volume \(\kappa_d\).
For a full lattice \(L\) let \(R(L)\) be its Euclidean covering
radius and \(L^*\) its dual. A unit upper triangular matrix has
diagonal entries one.

\begin{theorem}\label{tri}
For every \(d\ge2\) there is a real unit upper triangular matrix
\(T\) of order \(d\) such that
\[
 R(T\Z^d)^2\le \g d+O(\log d).
\]
In particular, a lattice with the half-open unit cube as a fundamental
domain can cover \(\R^d\) by balls of density \(d^{O(1)}\).
\end{theorem}

The other metric must cover space well and provide a distribution
with an exact second moment on \emph{every} translate of its dual.
For a typical unimodular lattice we deduce this property from the
smooth covering theorem of Ordentlich, Regev and Weiss
\cite{ORWs}. We need only counts in polynomially many spherical
caps, each uniformly over translations. A change of weights then
makes the moments exact.

With the metrics fixed, a weighted matching polynomial controls the
operator norm. Section~\ref{sec:optimal} shows that even optimizing
all individual variances gives the upper endpoint of \eqref{square}
for this method. The lower endpoint comes from the volume of the
operator ball.

\subsection*{Context}
The cut polygon is the dimension data entering the edge functional
of Alman, Li and Pratt \cite[Corollary 8.8]{ALP}. We work directly
with rational cuts. We recall the universal construction and the
order estimate from \cite{Cui} where needed, and give the reduction
to independent sets of representatives for an arbitrary profile.
The volume comparison uses all endpoint directions simultaneously.

For unrestricted lattices, simultaneous covering and quantization
properties were studied by Erez, Litsyn and Zamir \cite{ELZ}.
Ordentlich, Regev and Weiss proved a quadratic upper bound for
lattice covering density for general convex bodies \cite{ORW}.
The basis restriction in Theorem~\ref{tri} leads us to use random
shears and a cyclic permutation of the coordinates. For the
selection of rows we use the interlacing method of Marcus, Spielman
and Srivastava \cite{MSSI,MSSII}. The conditional distribution
of a row in our application depends on all preceding choices.
We include the argument that its second moments suffice.

\section{Three independent sets of representatives}\label{sec:rep}

Traverse the exposed lower boundary of the cut polygon from
\((a,0)\) to \((0,b)\). Its successive edge vectors are
\((-a_i,b_i)\), \(1\le i\le l\), where \(a_i,b_i>0\) and the
ratios \(b_i/a_i\) increase strictly. We call
\(\pi=((a_i,b_i))_{i=1}^l\) the profile. Then
\[
 f_\pi(c)=\sum_i\min(ca_i,b_i).
\]
For \(0<\theta<1\), integrating each summand gives
\[
 \sum_i a_i^\theta b_i^{1-\theta}
 =\theta(1-\theta)\int_0^\infty f_\pi(c)c^{-1-\theta}\,dc .
\]
Thus equality of these sums at one interior position for two
ordered cut functions forces equality everywhere. In the terminology
of \cite{Cui}, the base-two logarithm of the sum is the three-site
price.

For a ring \(D\) write \(\cS_\pi(D)\) for the \(b\)-by-\(a\)
matrices over \(D\), partitioned into \(b_i\)-by-\(a_j\) blocks,
with zero blocks when \(i>j\). In particular the possible nonzero
positions in each row form a suffix. These suffixes shrink as the
row index increases. Write \(R_M=\Z/M\Z\) and set
\begin{equation}\label{tuple}
 \mathcal T_\pi(x,S,y)=x^{\trp}S y,\qquad
 x\in R_M^b,\quad S\in\cS_\pi(R_M),\quad y\in R_M^a .
\end{equation}
Here \(x\) indexes the rows, \(y\) the columns, and \(S\) the slices.

For subsets \(J,\mathcal B,K\) of the output, matrix and input
spaces, respectively, define
\[
 \Phi(J,\mathcal B,K)=
 \sup\{|u^{\trp}C v|:u\in J,\ C\in\mathcal B,\ v\in K\}.
\]
Let \(h_M(\pi)\) denote \eqref{height} restricted to the profile
\(\pi\). A complete set of representatives in a free integer module
\(D\) contains one element of each class in \(D/MD\).

\begin{proposition}\label{univ}
The least height of an integral lift of \eqref{tuple} with cut
function \(f_\pi\) is \(h_M(\pi)\). Moreover,
\begin{equation}\label{phi}
 h_M(\pi)=\min_{J,\mathcal B,K}\Phi(J,\mathcal B,K),
\end{equation}
where the three sets range independently over complete sets of
representatives in \(\Z^b,\cS_\pi(\Z),\Z^a\), respectively.
In particular \(H_M(a,b)=\max_\pi h_M(\pi)\).
\end{proposition}

\begin{proof}
We first recall the flag argument of \cite{Cui}. Put
\(W(U)=\sum_s Z_sU\) and \(g(U)=\dim W(U)\).
The function \(g\) is submodular since \(W\) preserves sums and
\(W(U\cap U')\subseteq W(U)\cap W(U')\). If \(U,U'\) minimize
\(g(D)-c\dim D\) at \(c<c'\), respectively, compare them with
\(U\cap U'\) and \(U+U'\). Addition yields
\[
 (c'-c)\big(\dim U-\dim(U\cap U')\big)\le0.
\]
Thus the vertices are attained on nested pairs of subspaces,
starting with the common kernel and ending with the full input
space. The intersection of a rational subspace with the ambient
integer lattice is saturated. The successive quotients in these
flags are therefore free. By extending integral bases along them
and deleting the kernel and the unused output coordinates, we obtain
\begin{equation}\label{factor}
 Z_s=U C_s V,\qquad C_s\in\cS_\pi(\Z)
\end{equation}
with integral factors of inner dimensions \(b,a\). The same argument
for a single cut shows that reduction modulo a prime retains that cut.

Restrict a lift of \eqref{tuple} to the standard basis vectors at
both ends and the allowed matrix units in the middle. Reduce modulo
any prime dividing \(M\). If the last block occupied by a nonzero
input space is \(j\), its images under those units span the output
prefix through \(j\). Its dimension is at most the size of the input
prefix through \(j\). The prefixes attain these bounds, so the
restricted tuple has cut function \(f_\pi\). Restricting rows,
columns or slices can only decrease the cut function, by pushing
forward the output subspace and pulling back the input subspace.
Every lift consequently has cut function at least \(f_\pi\).
Choosing any three complete sets as in \eqref{phi} gives a lift
with all the prefix cuts, hence equality.

Given a tuple of profile \(\pi\), use the rows of \(U\), the
matrices \(C_s\) and the columns of \(V\) in \eqref{factor}, reduced
modulo \(M\), to select indices in \eqref{tuple}. Repetitions are
allowed. This transfers a least-height lift to the original tuple.
For the converse, one such lift is itself a tuple of profile \(\pi\),
and every admissible replacement for it has the same cut function.

It remains to show that every lift with cut function \(f_\pi\)
gives three complete sets. Factor it as in \eqref{factor} and let \(U_0,V_0\) denote the
square matrices indexed by the standard basis vectors. Then
\[
 U_0 C_S V_0\equiv S\pmod M.
\]
Every row and every column occurs in some allowed matrix unit.
Reduction modulo each prime divisor of \(M\) thus forces \(U_0,V_0\)
to be invertible over the corresponding field. Their determinants
are units in \(R_M\). It follows that \(S\mapsto C_S\bmod M\) is
an injection of \(\cS_\pi(R_M)\) into itself and hence a bijection.
Comparing the row indexed by \(x\) against the standard columns gives
\((U_x U_0^{-1}-x^{\trp})S=0\) over \(R_M\) for every allowed \(S\).
The matrix units give \(U_x=x^{\trp}U_0\) there. Likewise \(V_y=V_0y\).
Both endpoint sets are complete. All three indices vary independently,
which proves \eqref{phi}. There are finitely many profiles at fixed
ranks, and the universal tuple realizes each of them.
\end{proof}

\begin{example}\label{sparse}
For \(n\ge3\) take \(\pi=((n-1,1),(1,n-1))\).
Only the first row and last column of the core are allowed.
Centered representatives give
\[
 h_M(\pi)\le(2n-1)\lfloor M/2\rfloor^3 .
\]
This is \(o(M^3 n^{3/2})\) uniformly in \(M\). The lower bound in
Theorem~\ref{main} uses a particular profile. Alternating this
example with the single block gives profiles whose normalized
heights fail to converge even at fixed modulus.
\end{example}

\section{The modulus and the operator ball}\label{sec:modulus}

\subsection{Passing to the torus}
Define \(h_\infty(\pi)\) by replacing the three representative sets
in \eqref{phi} with compact subsets of the corresponding real spaces
and taking an infimum. Each set must cover its space by translations
by the corresponding integer lattice. Forbidden matrix coordinates
are omitted from the ambient space. Taking symmetric convex hulls
preserves the value of \(\Phi\).

\begin{samepage}
\begin{proposition}\label{radix}
For every profile and every \(M\ge2\),
\[
 (M-1)^3 h_\infty(\pi)\le h_M(\pi)\le M^3 h_\infty(\pi).
\]
The same inequalities hold for the single block and for the maximum
over profiles, with the corresponding definitions of \(S_\infty\)
and \(H_\infty\).
\end{proposition}
\end{samepage}

\begin{proof}
For the upper bound select representatives of the grid
\(M^{-1}\Z^d/\Z^d\) from each covering set and multiply by \(M\).
Conversely, given a complete set \(D\subset\Z^d\), form the compact set
\[
 K_D=\left\{\sum_{j\ge1}M^{-j}d_j:d_j\in D\right\}.
\]
Successive reduction and division show that the first \(l\) terms
represent the entire \(M^{-l}\)-grid modulo one. The tails tend to
zero uniformly, so the compact image of \(K_D\) in the torus is the
whole torus. Apply this to the three sets in \eqref{phi}. Expanding
the trilinear form in the three absolutely convergent series costs
the factor \((\sum_{j\ge1}M^{-j})^3=(M-1)^{-3}\).
\end{proof}

In particular, at every fixed pair of ranks,
\begin{equation}\label{supM}
 H_\infty(a,b)
 =\lim_{M\to\infty}\frac{H_M(a,b)}{M^3}
 =\sup_{M\ge2}\frac{H_M(a,b)}{M^3}
 =\inf_{M\ge2}\frac{H_M(a,b)}{(M-1)^3}.
\end{equation}
The relative error is at most \(3/M\) independently of the ranks.
Both sides of Proposition~\ref{radix} are sharp already for \(a=b=1\).
Each factor then has minimum possible maximum absolute value
\(\lfloor M/2\rfloor\), and the three maxima occur together.
Hence \(H_M(1,1)=\lfloor M/2\rfloor^3\) and \(H_\infty(1,1)=1/8\).
The two equalities alternate with parity.

\subsection{A volume comparison}
For origin-symmetric convex bodies \(K\subset\R^a\), \(J\subset\R^b\)
put
\[
 \cD(K,J)=\{C\in\R^{b\times a}: |u^{\trp}Cv|\le1
                      \text{ for all }u\in J,\ v\in K\}.
\]
Write \(|\cdot|\) for volume and set \(\kappa_0=1\).

\begin{lemma}\label{operator}
If \(r_K=(|K|/\kappa_a)^{1/a}\) and \(r_J=(|J|/\kappa_b)^{1/b}\), then
\[
 |\cD(K,J)|\le (r_Kr_J)^{-ab} V_{b,a},\qquad
 V_{b,a}=\prod_{j=0}^{a-1}\frac{\kappa_{b+j}}{\kappa_j}.
\]
Equality holds for Euclidean balls.
\end{lemma}

\begin{proof}
Steiner symmetrize \(K\) along the last coordinate, obtaining \(K'\).
Fix the last column \(c\) in \(C=[Z,c]\) and let \(D_c,D'_c\)
denote the feasible sections in \(Z\) before and after symmetrization.
For \((x,t)\in K'\) choose \((x,t_1),(x,t_2)\in K\) with
\(t=(t_1-t_2)/2\). For \(Z_1,Z_2\in D_c\) one has
\[
 \tfrac12(Z_1-Z_2)x+ct=\tfrac12[(Z_1x+ct_1)-(Z_2x+ct_2)]\in J^\circ,
\]
where \(J^\circ\) is the polar of \(J\). Thus \(D'_c\) contains
\((D_c-D_c)/2\). The Brunn--Minkowski inequality \cite{Gardner}
and integration in \(c\) show that the volume cannot decrease.
Rotations and transposition allow any direction in either body.
In dimension one the symmetric body is already an interval.

For completeness, keep the two volumes fixed and confine each body
to a centered ball containing its original value. A body of dimension
\(d\), outer radius at most \(R\) and inradius \(\rho\) has volume
at most \(2\rho\kappa_{d-1}R^{d-1}\). The resulting uniform inradius
bound and compactness of the uniformly Lipschitz support functions
give a compact class. Indeed a uniformly convergent sequence of
support functions gives a limit body, and the bodies lie between
\(1\pm o(1)\) dilates of that limit. These inclusions also give
continuity of \(|\cD|\). Choose a maximizing pair minimizing the
sum of the two integrals of squared distance to the origin.
Centering the fibers preserves the outer radius bound. The decrease
in the corresponding integral is the integral of fiber length
times squared fiber midpoint. It is positive unless the body has
the reflection symmetry, by continuity on the interior of the
projection. The two bodies are therefore balls.

It remains to compute the volume of the Euclidean operator norm
unit ball. Writing \(C=[x,Y]\), for \(\|x\|<1\) one must have
\(YY^{\trp}\preceq I-xx^{\trp}\). Substituting
\(Y=(I-xx^{\trp})^{1/2}Z\) leaves an operator norm unit ball in
one fewer column and gives Jacobian \((1-\|x\|^2)^{(a-1)/2}\).
Its integral over \(\bb_b\) is \(\kappa_{b+a-1}/\kappa_{a-1}\)
by slicing \(\bb_{b+a-1}\). Induction gives the product in the lemma.
\end{proof}

\begin{proposition}\label{lower}
For the single block,
\begin{equation}\label{oplower}
 S_M(a,b)\ge L_M(a,b):=
 \frac{(M-1)^3}{\kappa_a^{1/a}\kappa_b^{1/b} V_{b,a}^{1/(ab)}}.
\end{equation}
The same lower bound holds for half the difference between the
largest and smallest entries of each lift of \eqref{tuple} attaining
the single-block cut function.
\end{proposition}

\begin{proof}
The convex hull of any complete representative set in dimension
\(d\) has volume at least \((M-1)^d\). Indeed, it contains
\((M-1)K_D\) from Proposition~\ref{radix}, and a covering set
has volume at least one by integration over the torus.
Use the factorization in Proposition~\ref{univ}. Take the ordinary
convex hull \(P\) at the output, set \(J=(P-P)/2\), and use the
symmetric convex hulls \(K,\mathcal B\) at the input and core.
Brunn--Minkowski gives \(|J|\ge |P|\). Subtracting two evaluations
with the same input and core gives
\(\mathcal B\subseteq\Delta\cD(K,J)\) for the half-span \(\Delta\).
Apply Lemma~\ref{operator} and the three volume lower bounds.
\end{proof}
\subsection{The aspect ratio}
Assume \(a\le b\), by transposition of the operator ball.
Stirling's formula gives
\(\log\kappa_j=\tfrac j2\log(2\pi e/j)+O(\log(j+2))\) for \(j\ge1\).
With \(0\log0=0\) it follows that
\begin{align*}
 \frac{\log V_{b,a}}{ab}
 &=\frac12\log(2\pi e/b)
   -\frac1{2a}\sum_{j=0}^{a-1}D(j/b)+O\big(\log(b+2)/b\big),\\
 D(x)&=(1+x)\log(1+x)-x\log x .
\end{align*}
The function \(D\) is bounded and increasing on \([0,1]\), so the
sum with its prefactor differs from
\((2r)^{-1}\int_0^r D(x)\,dx=F(r)\) by \(O(1/a)\), uniformly
down to \(r=0\). Substituting the two endpoint volumes now gives
\begin{equation}\label{lowerasym}
 \frac{L_M(a,b)}{(M-1)^3 \mathcal N(a,b)}
 =\g^{3/2}q(r)\left(1+O\left(\frac{\log m}{m}\right)\right).
\end{equation}

To check monotonicity, let \(X,Y\) be independent uniform variables
on \((0,1)\). Integration gives \(2F(r)=1+\E\log(Y+rX)\). Hence
\(2rF'(r)=\E[r/(r+Y/X)]\). For \(Z\) equal in law to its reciprocal
one can replace \(r/(r+Z)\) inside the expectation by
\[
 \frac{2r^2+r(Z+1/Z)}{2(1+r^2+r(Z+1/Z))}.
\]
This increases strictly with \(|\log Z|\) for \(0<r<1\).
For \(\Theta\) uniform on \((0,\pi/2)\), both \(Y/X\) and
\(\tan^2\Theta\) have the reciprocal symmetry. For \(0<s<1\),
\[
 \PP(Y/X\le s)=s/2 < (2/\pi)\arctan\sqrt{s}
 =\PP(\tan^2\Theta\le s),
\]
where the inequality follows from concavity of the arctangent on
\([0,1]\). Thus \(|\log\tan^2\Theta|\) strictly stochastically
dominates \(|\log(Y/X)|\). Substitution of \(t=\tan\Theta\) gives
\[
 2rF'(r)<\frac2\pi\int_0^\infty\frac{r\,dt}{(r+t^2)(1+t^2)}
       =\frac{\sqrt r}{1+\sqrt r}.
\]
This proves \((\log q)'<0\) on \((0,1)\). Evaluating \eqref{qdef} at the
endpoints completes the lower part of Theorem~\ref{main}.

\section{Covering with a unit triangular basis}\label{sec:tri}

The obstruction to a direct second moment estimate is that a
low-dimensional central section of a high-dimensional ball can be
much larger than the ball itself. We restrict the set of points
counted in the first moment. A cyclic permutation gives the needed
section bounds at a cost of only a factor of the dimension.

\begin{lemma}\label{hit}
For every \(d\ge2\) there is a real unit upper triangular matrix
\(T\) of order \(d\) such that the image of
\(\sqrt{\g d}\,\bb_d\) in \(\R^d/T\Z^d\) has Haar probability
at least \(c d^{-2}\) for an absolute \(c>0\).
\end{lemma}

\begin{proof}
Put \(D_d=\sqrt{\g d}\,\bb_d\), \(V_d=|D_d|\), and
\[
 E_d=\{z\in\R^d:\ \textstyle\sum_{j=1}^i z_j^2\le\g i
                                \text{ for }1\le i\le d\}.
\]
Then \(|E_d|\ge V_d/d\). In fact for \(z\in D_d\), the increments
\(z_j^2-\g\) have nonpositive sum. Start the cyclic order just
after a maximum of the partial sums, including the initial zero.
Every new partial sum is nonpositive, including those crossing
the end of the old order. The \(d\) cyclic copies of \(E_d\)
therefore cover \(D_d\). Stirling's formula gives \(V_d\asymp d^{-1/2}\).

Choose the entries of \(T\) above the diagonal independently
and uniformly in \([0,1)\). Given \(T\), let \(x\) be uniform modulo
\(T\Z^d\). The half-open unit cube is a fundamental domain, as one
sees by reducing the coordinates from last to first. For
\(N=\#((x+T\Z^d)\cap E_d)\), unfolding the two moments gives
\begin{equation}\label{unfold}
 \E_x N=|E_d|,\qquad
 \E_x N^2=\sum_{h\in\Z^d}\int_{E_d}\one_{E_d}(z+Th)\,dz .
\end{equation}

Group the nonzero \(h\)'s by their last nonzero index \(i\) and
its value \(k\). For fixed \(z\in E_d\), the first \(i-1\)
coordinates of \(z+Th\) are \(z_{<i}+T_{<i,<i}h_{<i}+kw\), with
\(w=T_{<i,i}\). Given the leading submatrix, \(kw\) is uniform
modulo its lattice. Indeed \(w\) is uniform in a fundamental cube,
and multiplication by a nonzero integer preserves normalized Haar
measure. Summing over \(h_{<i}\) and averaging in \(w\) integrates
over all of \(\R^{i-1}\). Keep only the constraint at index \(i\)
in the second indicator of \eqref{unfold}. The resulting bound,
summed over \(k\ne0\), is
\[
 \sum_{k\ne0} f_i(z_i+k),\qquad
 f_i(t)=\int_{\R^{i-1}}\one_{\{\|y\|^2+t^2\le\g i\}}\,dy ,
\]
where \(f_1\) is an interval indicator.

For a nonnegative even function decreasing on the positive half-line,
the sum over any translate of \(\Z\) is at most its integral plus
twice its supremum. Keep the two points adjacent to zero and compare
the two remaining sums to integrals. Here \(\int f_i=V_i\) and,
for \(i\ge2\),
\[
 \sup f_i=V_{i-1}\left(\frac{i}{i-1}\right)^{(i-1)/2}
 \le e^{1/2}V_{i-1}.
\]
The contribution at each \(i\) is thus \(O(i^{-1/2})\) for each
fixed \(z\). Including \(h=0\) gives
\[
 \E_{T,x}N^2\le |E_d|\left(1+C\sum_{i=1}^d i^{-1/2}\right)
 \le C'|E_d|\sqrt d .
\]
By Cauchy--Schwarz, \(\PP_{T,x}(N>0)\ge c|E_d|/\sqrt d\ge c'd^{-2}\).
Some fixed \(T\) attains at least this probability.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tri}]
Let \(n\) be the desired dimension, \(h=\lceil4\log_2 n\rceil\),
and \(d=n-h\), initially for large \(n\). Choose \(T\) by
Lemma~\ref{hit}. In its torus let \(A_0\) be the image of \(D_d\).
Choose \(w_j\) successively and put
\[
 A_j=A_{j-1}\cup(w_j+A_{j-1}),\qquad 1\le j\le h .
\]
Averaging over the new shift shows that the uncovered fraction
can be made at most the square of the preceding fraction.
Consequently the complement of \(A_h\) has measure at most
\((1-cd^{-2})^{2^h}\le\exp(-c n^2)\).

A nonzero vector of \(T\Z^d\) has length at least one, by its
last nonzero coordinate. Thus a ball of radius \(1/n\) embeds in
the torus. Its measure is \(\kappa_d n^{-d}=\exp(-O(n\log n))\).
Every point is therefore within \(1/n\) of \(A_h\).
Take representatives of the \(w_j\) as columns of a matrix \(B\).
The required basis is
\[
 \widehat T=\begin{pmatrix}T&B\\0&I_h\end{pmatrix}.
\]
Given a target, first subtract integer multiples of the new columns
to place its last \(h\) coordinates in \([0,1)^h\). The definition
of \(A_h\) now allows a further subtraction of a subset of these
columns and a vector of the old lattice, making the norm in the first
\(d\) coordinates at most \(\sqrt{\g d}+1/n\). Each last coordinate
has absolute value at most one. Thus
\[
 R(\widehat T\Z^n)^2\le(\sqrt{\g d}+1/n)^2+h
                   \le \g n+O(\log n).
\]
Enlarging the constant handles smaller dimensions. The covering
density is \(\kappa_n R(\widehat T\Z^n)^n=n^{O(1)}\) by Stirling's
formula and the determinant-one property.
\end{proof}

\begin{corollary}\label{triMSE}
For \(L=T\Z^d\) with \(T\) unit upper triangular and \(x\) uniform
modulo \(L\), the infima of \(R(L)^2/d\) and
\(\E\dist(x,L)^2/d\) both tend to \(\g\).
\end{corollary}
\begin{proof}
The lower bounds are \(\kappa_d^{-2/d}/d\) and
\(\kappa_d^{-2/d}/(d+2)\), respectively. The first follows from
volume. For the second, replace the Voronoi cell by the centered
ball of equal volume, which can only decrease the integral of
squared norm. Both upper bounds follow from Theorem~\ref{tri}.
\end{proof}
\section{Exact moments on every dual translate}\label{sec:dual}

The following use of smooth covering avoids a symmetry assumption
on the lattice. We take the exponent \(400\) for convenience in
a union bound. Let \(s_d\) be determined by
\(\kappa_d s_d^d=d^{400}\) and put \(v_d=s_d^2/(d+2)\).
In particular,
\begin{equation}\label{sd}
 s_d^2/d=\g+O((\log d)/d),\qquad v_d=\g+O((\log d)/d).
\end{equation}

\begin{theorem}\label{dual}
For all sufficiently large \(d\), a unimodular lattice \(L\) chosen
with Haar--Siegel probability satisfies the following two properties
simultaneously with probability \(1-O(d^{-3})\).
\begin{enumerate}
\item The covering radii of \(L\) and \(L^*\) are at most \(s_d\).
\item For every \(x\in\R^d\) there is a random vector \(Z\) supported
on \((x+L^*)\cap s_d\bb_d\) with
\(\E Z=0\) and \(\E ZZ^{\trp}=v_d I_d\).
\end{enumerate}
\end{theorem}

\begin{proof}
We use the following form of the smooth covering theorem
\cite[Theorem 1.2]{ORWs}. For \(d>25\), \(0<\epsilon,\delta<1\),
and a bounded convex body \(K\) of volume at least
\(C(\epsilon\delta)^{-13/2}d^3\), a random unimodular lattice
satisfies
\begin{equation}\label{smooth}
 \left|\frac{\#((x+L)\cap K)}{|K|}-1\right|\le\epsilon
                   \qquad(x\in\R^d)
\end{equation}
except on an event of probability at most \(\delta\).
The automorphism \(g\mapsto g^{\dual}\) of \(\mathrm{SL}_d(\R)\)
preserves \(\mathrm{SL}_d(\Z)\) and the induced invariant probability.
Thus \(L^*\) has the same distribution as \(L\).

\smallskip
\noindent\emph{Counting caps.}
Take \(\epsilon=d^{-10}\), \(\delta=d^{-17}\).
Use \eqref{smooth} on the whole ball for \(L\) and \(L^*\), which
gives the first assertion. For the dual lattice also use the
following caps. Form all nonzero sums of at most four signed
coordinate vectors, with repetitions allowed, and normalize them to
unit length. For each resulting direction \(u\) use the caps
\[
 \{z\in s_d\bb_d:u\cdot z\ge t s_d\},\qquad
 t=0,\epsilon,2\epsilon,\ldots,1,
\]
retaining those of relative volume at least \(\epsilon\).
Add the cap of relative volume exactly \(\epsilon\) in each direction.
Every retained body has volume at least \(d^{390}\), which exceeds
\(Cd^{3+(10+17)13/2}\) for large \(d\). There are \(O(d^{14})\)
events. The union bound costs \(O(d^{-3})\), with no union over
translations.

\smallskip
\noindent\emph{Approximate moments.}
Fix a lattice satisfying these estimates, and fix any \(x\).
Let \(\nu\) be uniform on the points of \((x+L^*)\cap s_d\bb_d\)
after division by \(s_d\), and let \(\mu\) be uniform on \(\bb_d\).
By dividing cap counts by whole-ball counts, the probabilities of
the tested caps differ from their volume proportions by \(O(\epsilon)\).
Every omitted cap is contained in the cap of relative volume
\(\epsilon\) in the same direction, so the same absolute error
bound applies to it.

For \(1\le k\le4\), round \((u\cdot y)_+\) down to the grid of
mesh \(\epsilon\) before taking its \(k\)th power. The pointwise
error is at most \(k\epsilon\), and the step function is a nonnegative
combination of cap indicators with coefficients summing to one.
Using both signs of \(u\) controls the signed moments. Finally
\[
 \prod_{j=1}^k y_{i_j}=\frac{1}{2^k k!}
 \sum_{\sigma\in\{\pm1\}^k}
 \left(\prod_{j=1}^k\sigma_j\right)
 \left(\sum_{j=1}^k\sigma_j y_{i_j}\right)^k .
\]
The unnormalized directions have length at most four.
All coordinate monomials of degree at most four therefore have
expectations under \(\mu,\nu\) differing by \(O(\epsilon)\).

\smallskip
\noindent\emph{Exact moments.}
Equip \(\R^d\oplus\Sym_d\) with the Euclidean and Frobenius inner
products, and define
\[
 \phi(y)=(y,yy^{\trp}-I_d/(d+2)),\quad
 m_\nu=\E_\nu\phi,\quad G_\sigma=\E_\sigma\phi\phi^{\trp}
                 \quad(\sigma=\mu,\nu).
\]
Here the last product is a rank-one operator on the direct sum.
In the standard orthonormal basis of symmetric matrices each
coordinate is a bounded linear combination of at most two monomials.
Since \(\E_\mu\phi=0\), we obtain
\[
 \|m_\nu\|=O(d\epsilon),\qquad
 \|G_\nu-G_\mu\|_{\op}=O(d^2\epsilon).
\]
Rotational invariance and \(\E_\mu\|y\|^4=d/(d+4)\) give
\begin{align*}
 \langle(a,Q),G_\mu(a,Q)\rangle
 &=\frac{\|a\|^2}{d+2}
   +\frac{2}{(d+2)(d+4)}
    \left(\|Q\|_F^2-\frac{(\tr Q)^2}{d+2}\right).
\end{align*}
Indeed \(\E_\mu y_1^4=3\E_\mu y_1^2y_2^2\) by rotation in a
coordinate plane, and expansion of the fourth radial moment gives
\(\E_\mu y_1^2y_2^2=1/((d+2)(d+4))\). Diagonalize \(Q\) to obtain
the displayed formula. As \((\tr Q)^2\le d\|Q\|_F^2\),
\(\lambda_{\min}(G_\mu)\ge 4/((d+2)^2(d+4))\).
It follows that \(G_\nu\) is invertible with
\(\|G_\nu^{-1}\|_{\op}=O(d^3)\).

Multiply the mass at \(y\) by \(1-\langle G_\nu^{-1}m_\nu,\phi(y)\rangle\).
This factor is positive for large \(d\), since \(\|\phi(y)\|\le3\)
and \(d^4\epsilon=o(1)\). The resulting unnormalized expectation
of \(\phi\) is \(m_\nu-G_\nu G_\nu^{-1}m_\nu=0\).
Normalizing and scaling by \(s_d\) proves the second assertion.
\end{proof}

Partial rows will require a bound on the cost of rounding a single
coordinate of a dual basis. The freedom to rotate both lattices
allows such a choice.

\begin{lemma}\label{basis}
For every sufficiently large \(d\) there is an upper triangular
matrix \(B_d\) with positive diagonal such that \(L=B_d\Z^d\)
satisfies both conclusions of Theorem~\ref{dual} and
\[
 \max_{1\le j\le d}\frac{1}{4(B_d)_{jj}^2}\le s_d^2.
\]
\end{lemma}
\begin{proof}
In \(L^*\) choose a shortest nonzero vector, then a shortest
nonzero vector in the lattice projected off its span, and continue.
At each step the vector is primitive, so it extends to a basis of
the projected lattice. This also shows inductively that each
projection is a lattice and that lifts of the chosen vectors give
a basis of \(L^*\). Orthogonal projection does not increase covering
radius. In any nonzero lattice, the midpoint of a shortest nonzero vector
is at distance half its length from the lattice, by the triangle
inequality. Thus all Gram--Schmidt lengths of this basis are at
most \(2s_d\). After rotation its basis matrix is upper triangular
with these lengths on the diagonal. Reverse both axes to get a
lower triangular dual basis. Its inverse transpose is the required
\(B_d\). All covering and moment statements are rotation invariant.
\end{proof}

\section{A conditional choice of rows}\label{sec:rows}

For nonnegative edge weights \(v=(v_{ij})\) on the complete
bipartite graph with \(b\) rows and \(a\) columns define
\[
 p_v(t)=\sum_D(-1)^{|D|}t^{a+b-2|D|}\prod_{ij\in D}v_{ij},
\]
the sum being over matchings, including the empty matching.
Write \(\rho(v)\) for its largest zero. In vertex-deleted graphs
the exponent starts with the remaining number of vertices.

\begin{lemma}\label{select}
Suppose a real \(b\)-by-\(a\) matrix \(W\) is sampled one row at
a time, with a finite set of choices at each step. In any fixed
order, assume that row \(i\), written as a column \(w_i\), satisfies
\[
 \E[w_iw_i^{\trp}\mid\text{earlier choices}]
       =\operatorname{diag}(v_{i1},\ldots,v_{ia})
\]
for every history of positive probability. Then some outcome has
\[
 \|W\|_{\op}\le\rho(v)\le\sqrt{D_R}+\sqrt{D_C},\qquad
 D_R=\max_i\sum_j v_{ij},\quad D_C=\max_j\sum_i v_{ij}.
\]
\end{lemma}

\begin{proof}
We give the conditional form of the interlacing argument
\cite{MSSI,MSSII}. Form the symmetric matrix and polynomial
\[
 H(W)=\begin{pmatrix}0&W\\ W^{\trp}&0\end{pmatrix},\qquad
 P(z)=\det(\operatorname{diag}(z)-H(W)).
\]
The polynomial is multiaffine and stable, meaning that it has no
zero when every variable has positive imaginary part. This follows
from the positive definite imaginary part of the matrix in the
determinant.

Averaging over an unchosen row \(i\) replaces the polynomial with
that row initially set to zero by the result of applying
\[
 1-\sum_j v_{ij}\partial_{z_i}\partial_{z_{b+j}} .
\]
Indeed, mixed products of distinct entries have zero expectation
and a square has coefficient minus the complementary principal
minor. Integrate the final choice first. Its operator is independent
of earlier choices, so induction gives the product of the remaining
row operators at any stage. At the root they act on \(\prod_i z_i\),
giving \(p_v(t)\) on setting all variables equal to \(t\).

Each row operator factors into single-edge operators by multiaffinity.
To see that \(1-w\partial_x\partial_y\), \(w\ge0\), preserves
stability, fix the other variables in the upper half-plane. If the
coefficient of \(xy\) is zero there is nothing to check. Otherwise
divide by it and write the polynomial as
\((x+\alpha)(y+\beta)-\gamma\).
Sending \(y\) to \(+i\infty\) in the root in \(x\) gives
\(\operatorname{Im}\alpha\ge0\). For each \(x\) in the upper
half-plane the operator adds \(w/(x+\alpha)\) to the root in \(y\).
Its imaginary part can only decrease.

At a given choice of row, allow an arbitrary probability distribution
on its children with positive original probability. Before averaging
future rows, leave those rows zero. Averaging the determinant over
this one row still gives a stable polynomial. Indeed, deleting its
vertex gives a fixed matrix \(D\) with positive definite imaginary
part, and the Schur complement gives
\[
 \det D\,\big(z_i-\E\,d^{\trp}D^{-1}d\big)
\]
for the real incident vector \(d\). The imaginary part of \(D^{-1}\)
is negative definite. Applying all future row operators preserves
stability. On the diagonal every convex combination of the child
polynomials is therefore real-rooted and monic.

Some child has largest zero at most that of the parent. Otherwise
choose a real \(t\) strictly between the parent's largest zero and
the least of the children's largest zeros. Some child is positive
at \(t\), since the parent is. Along the segment from the parent
to that child the largest zero must cross \(t\), contrary to positivity
there. Iteration gives the norm bound since the largest eigenvalue
of \(H(W)\) is \(\|W\|_{\op}\).

Finally, for a weighted graph \(G\) and vertex \(i\), separating
matchings at \(i\) gives
\begin{equation}\label{delete}
 \frac{p_G(t)}{p_{G-i}(t)}
 =t-\sum_{j\sim i}v_{ij}\frac{p_{G-i-j}(t)}{p_{G-i}(t)}.
\end{equation}
If some weight is positive, fix \(t>\sqrt{D_R}+\sqrt{D_C}\).
Induct over induced subgraphs starting with the empty graph.
The ratio at a row vertex is greater than \(\sqrt{D_C}\) and at
a column vertex greater than \(\sqrt{D_R}\). For example, the
row estimate follows from \(t-D_R/\sqrt{D_R}>\sqrt{D_C}\).
This proves positivity throughout the induction. If all weights
are zero the conclusion is immediate.
\end{proof}
\section{Lifting all cut profiles}\label{sec:upper}

Fix a profile \(\pi\). For an invertible lower triangular matrix
\(A\) of order \(b\) with unit diagonal and an invertible upper
triangular matrix \(B\) of order \(a\), choose representatives of
the two endpoint residue spaces satisfying
\[
 \|Au\|\le M R(A\Z^b),\qquad
 \|By\|\le M R(B\Z^a).
\]
For example, for a representative \(u_0\) subtract \(M\) times an
integer vector whose image is a closest lattice point to \(Au_0/M\).
Fix these choices for all slices. For an integral core \(C\) put
\begin{equation}\label{metric}
 W=A^{\dual}(C/M)B^{-1},\qquad
 |u^{\trp}C y|\le M^3 R(A\Z^b)R(B\Z^a)\|W\|_{\op}.
\end{equation}
We must choose \(C\) in a prescribed residue class of \(\cS_\pi(\Z)\).

\subsection{One block}
By reversing both axes in Theorem~\ref{tri}, take \(A\) with
\[
 R(A\Z^b)^2/b\le\g+O((\log b)/b).
\]
For the single block let \(B=B_a\) from Lemma~\ref{basis}.
Choose the rows of \(C\) from last to first. Given the rows below
\(i\), the possible transposes of row \(i\) in \(W\) are precisely
a translate of \(B^{\dual}\Z^a\). This uses the unit diagonal of
\(A^{\dual}\) and the freedom to add any integer row to row \(i\)
of \(C/M\). Apply Theorem~\ref{dual} conditionally to this translate.
Lemma~\ref{select} gives a choice with
\(\|W\|_{\op}\le\sqrt{v_a}(\sqrt a+\sqrt b)\).
Consequently
\[
 \frac{S_M(a,b)}{M^3 \mathcal N(a,b)}
 \le\frac{R(A\Z^b)}{\sqrt b}\,\frac{s_a}{\sqrt a}\,\sqrt{v_a}
 \le\g^{3/2}+O((\log m)/m).
\]
Here and below the argument is applied separately to each slice.
Only the representatives at the two ends must agree across slices.

\subsection{The cost of a split}
When a row has a forbidden prefix, its choices need not form a
full dual translate. We first record the one-dimensional substitute.
On every translate of \(h\Z\) there is a finite law of mean zero
and any prescribed variance at least \(h^2/4\). The nearest two
bracketing points at distances \(s,h-s\) give variance \(s(h-s)\)
with the centered probabilities. A more distant bracketing pair
gives arbitrarily large variance, and one can mix the two laws.

For large \(a\), set
\[
 k=\left\lceil a^{1/4}\sqrt{\log a}\right\rceil,\qquad
 \eta_a=a^{-1/4}\sqrt{\log a}.
\]
Partition the \(a\) columns into consecutive groups of length \(k\)
and a possible shorter final group. Mark a full group if more than
\(b/\sqrt a\) row suffixes start strictly inside it. Each row splits
at most one group, so there are at most \(\sqrt a\) marked groups.
Put \(v=v_k\) and \(l=1/(2\sqrt v)\).
Form \(B\) as a block diagonal matrix, using \(B_k\) from
Lemma~\ref{basis} on each unmarked full group and \(lI\) on
the other groups. Squared radii add under orthogonal sums, and
\(l\) remains bounded. Hence
\begin{equation}\label{input}
 \frac{R(B\Z^a)^2}{a}
 \le\frac{s_k^2}{k}+O\left(\frac{k}{\sqrt a}\right)
 \le\g+O(\eta_a).
\end{equation}

Choose the rows from last to first. In row \(i\) of
\(A^{\dual}(C/M)\), the contribution from the rows below vanishes
on the forbidden prefix because the suffixes are nested. Right
multiplication by the upper triangular \(B^{-1}\) preserves that
zero prefix. Use the exact dual law on each fully allowed unmarked
full group. In the scalar groups, use the one-dimensional law of
variance \(v\) at each allowed position. Forbidden entries remain
zero.

A split inside an unmarked full group requires one more step.
Choose the entries in that group from left to right. At an allowed
position \(j\), with earlier entries fixed, the transformed coordinate
ranges over a translate of \((B_k)_{jj}^{-1}\Z\), with \(j\) now
indexed locally. Use conditional mean zero and variance
\(1/(4(B_k)_{jj}^2)\). By Lemma~\ref{basis}, these variances are at
most \(K=s_k^2=O(k)\). Their mixed moments vanish by conditional
centering. Use independent group choices given the lower rows.
The row second moments are then fixed diagonal matrices, irrespective
of the conditional shifts. The maximum row and column sums satisfy
\[
 D_R\le av+kK,\qquad D_C\le bv+Kb/\sqrt a.
\]
The first bound uses the length of a split group and the second uses
the marking rule. The choice of \(k\) balances \((\log k)/k\) against
\(k/\sqrt a\), and \(k^2/a=O(\eta_a^2)\). Since \(v=\g+O((\log k)/k)\),
both \(D_R/a\) and \(D_C/b\) are at most \(\g+O(\eta_a)\).
The conditional distributions have finite support. Thus
Lemma~\ref{select} yields an allowed \(C\) with
\[
 \|W\|_{\op}\le(\sqrt a+\sqrt b)(\sqrt{\g}+O(\eta_a)).
\]
Combining \eqref{metric}, \eqref{input} and the output estimate,
then using Proposition~\ref{univ}, proves the last inequality
of \eqref{mainbound}, since \(a\ge m\) and
\(x^{-1/4}\sqrt{\log x}\) is eventually decreasing. This completes
the proof of Theorem~\ref{main}.

\begin{corollary}\label{cluster}
For any sequence \(M(n)\to\infty\) the sequences
\[
 \frac{H_{M(n)}(n,n)}{M(n)^3 n^{3/2}}\quad\text{and}\quad
 \frac{H_\infty(n,n)}{n^{3/2}}
\]
have difference tending to zero. The same holds with \(S\) in place of \(H\).
\end{corollary}
\begin{proof}
Equation~\eqref{supM} and Theorem~\ref{main} bound the second
sequence uniformly for large \(n\). Apply Proposition~\ref{radix}.
\end{proof}

\section{The best bound from fixed diagonal second moments}\label{sec:optimal}

We now isolate what can be gained by changing the two metrics and
the individual variances. Throughout this section the profile has
one block. Let \(A\) be invertible lower triangular, now with
arbitrary nonzero diagonal, and let \(B\) be any invertible matrix.
Set \(\alpha_i=|A_{ii}|\). A matrix of weights \(v\) is admissible
if, for every \(i\) and every \(x\in\R^a\), some finitely supported
law on
\[
 x+\alpha_i^{-1}B^{\dual}\Z^a
\]
has second moment \(D_i=\operatorname{diag}(v_{i1},\ldots,v_{ia})\).
This is an uncentered second moment. Combining \eqref{metric} and
Lemma~\ref{select} leads to the quantity
\[
 \cC_{a,b}=\inf_{A,B,v}R(A\Z^b)\,R(B\Z^a)\,\rho(v)
\]
under this admissibility requirement. Since the available row
lattice is scaled by the reciprocal diagonal entry, the argument
of Section~\ref{sec:upper} gives
\(S_M(a,b)/M^3\le\cC_{a,b}\). Put \(c_d=\kappa_d^{-2/d}/d\)
and let \(\one\) denote the all-ones matrix of weights.

\begin{samepage}
\begin{theorem}\label{best}
For every \(a,b\ge1\),
\[
 \cC_{a,b}\ge \sqrt{ab}\,c_a\sqrt{c_b}\,\rho(\one).
\]
Moreover \(\cC_{a,b}/\mathcal N(a,b)\to\g^{3/2}\) as \(\min(a,b)\to\infty\).
The limit is unchanged if all the laws must have mean zero.
\end{theorem}
\end{samepage}

We separate the roles of the edge weights and of the lattice volumes.

\begin{lemma}\label{convex}
For strictly positive weights,
\[
 \rho(v)\ge\sqrt{\bar v}\,\rho(\one),\qquad
 \bar v=\left(\prod_{i,j} v_{ij}\right)^{1/(ab)}.
\]
\end{lemma}
\begin{proof}
Fix a vertex \(o\) of a connected graph. Its path tree has as vertices
all simple paths starting at \(o\), including the path of length zero.
An edge appends one edge \(e\) of the graph and has adjacency weight
\(\sqrt{v_e}\). Let \(T\) be the weighted adjacency matrix and
\(\chi_T\) its characteristic polynomial. The weighted form of
Godsil's path tree identity \cite{Godsil} is
\[
 \frac{\chi_T(t)}{\chi_{T-o}(t)}=\frac{p_G(t)}{p_{G-o}(t)} .
\]
Indeed a Schur complement at the root gives the same recursion as
\eqref{delete}. The branches are path trees rooted at the neighbors
in \(G-o\), so induction proves the identity.

The largest zero of \(p_G\) equals the top eigenvalue of \(T\).
To see this, induct on connected graphs, starting with one vertex.
Each component of \(G-o\) contains a neighbor of \(o\). By induction
the top zeros of the two denominators agree, since graph polynomials
multiply over components. This common value is strictly smaller
than the top eigenvalue of \(T\). Indeed one can extend a positive
top eigenvector of a maximizing branch by a small positive component
at the root and zero elsewhere to increase its Rayleigh quotient.
Above the common denominator threshold the identity therefore gives
the claimed equality.

For the complete bipartite graph put \(u_e=\log v_e\). By the
closed walk expansion,
\[
 \log\rho(e^u)=\lim_{k\to\infty}
        \frac1{2k}\log\tr(T^{2k})
\]
is convex in \(u\), since each trace is a sum of exponentials of
linear functions. This is the spectral log-convexity principle
of Kingman \cite{Kingman} in this setting. Average \(u\) over all
row and column permutations. The average is the constant
\(\log\bar v\) on every edge, while the largest matching root is
unchanged by each permutation. Convexity and homogeneity give
the result.
\end{proof}

\begin{lemma}\label{ones}
As \(m=\min(a,b)\to\infty\), uniformly in the other rank,
\[
 \rho(\one)=(\sqrt a+\sqrt b)\big(1+O(m^{-1/2})\big).
\]
\end{lemma}
\begin{proof}
Write \(h=|a-b|\). Counting matchings gives
\(p_{\one}(t)=t^h P_m(t^2)\), where the monic generalized Laguerre
polynomials here have the form
\[
 P_i(X)=\sum_{j=0}^i(-1)^j\binom ij\binom{i+h}j j!X^{i-j}.
\]
Comparing coefficients gives \(P_0=1\), \(P_1=X-h-1\), and
\[
 P_i=(X-2i-h+1)P_{i-1}-(i-1)(i+h-1)P_{i-2}.
\]
Thus \(P_m\) is the characteristic polynomial of the symmetric
tridiagonal matrix with diagonal \(2i+h-1\) and entry
\(\sqrt{i(i+h)}\) between positions \(i\) and \(i+1\).
Its largest row sum is at most \((\sqrt a+\sqrt b)^2\).
With \(\ell=\lfloor\sqrt m\rfloor\), the indicator of the last
\(\ell\) coordinates has Rayleigh quotient at least
\[
 a+b-2\ell+2(1-1/\ell)\sqrt{(a-\ell)(b-\ell)}.
\]
Their relative difference is \(O(m^{-1/2})\), which proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{best}]
Each \(v_{ij}\) is positive, since a translate can be chosen with
no point having zero \(j\)th coordinate. Apply \(D_i^{-1/2}\)
to the random vector for row \(i\). Its expected squared length
is \(a\), so each transformed translate has a point in
\(\sqrt a\,\bb_a\). Comparing volume with covolume gives
\[
 \kappa_a a^{a/2}\ge
    \alpha_i^{-a}|\det B|^{-1}\left(\prod_j v_{ij}\right)^{-1/2}.
\]
Taking geometric means yields
\[
 \bar v\ge c_a|\det A|^{-2/b}|\det B|^{-2/a}.
\]
The endpoint covering radii are at least
\(\sqrt{bc_b}|\det A|^{1/b}\) and \(\sqrt{ac_a}|\det B|^{1/a}\).
Multiplying by the bound of Lemma~\ref{convex} cancels both
determinants, giving the finite inequality. Now apply
Lemma~\ref{ones} and \(c_d\to\g\). The single-block construction
in Section~\ref{sec:upper} gives the matching upper limit with
centered laws.
\end{proof}

\section{An application to fixed positional digits}\label{sec:digits}

Consider \(M=16\). A \(k\)-digit representation here means a sum
\(\sum_{j=0}^{k-1}16^j D_j\), where the entries of each \(D_j\)
are in \(\{-8,\ldots,7\}\). The cut inequalities apply to the sum.
Let \(d(a,b)\) be the least \(k\) that suffices for every tuple
in \eqref{height}. Adding eight to each digit shows that the
representable integers form the interval
\[
 [-8R_k,7R_k]\cap\Z,\qquad R_k=(16^k-1)/15 .
\]
Its half-span is \((16^k-1)/2\). Thus the upper bound on height
and the lower bound on half-span play different roles.

\begin{corollary}\label{digitband}
Put \(N_k=16^{2(k-3)/3}\). For all sufficiently large integers \(k\),
\[
 2N_k\le a,b\le 6N_k\qquad\Longrightarrow\qquad d(a,b)=k .
\]
\end{corollary}
\begin{proof}
By Theorem~\ref{main} and monotonicity of \(\mathcal N\),
\[
 \frac{H_{16}(a,b)}{16^k}
 \le 2\g^{3/2}6^{3/2}+o(1)<\frac7{15}
\]
with a fixed positive margin for large \(k\). Since \(7R_k/16^k\)
tends to \(7/15\), \(k\) digits suffice. In the other direction,
\(q(r)\ge e^{-1/4}\), so \eqref{lowerasym} gives
\[
 \frac{L_{16}(a,b)}{16^k}
 \ge (15/16)^3\,2e^{-1/4}\g^{3/2}2^{3/2}-o(1)>\frac1{32}.
\]
The two leading constants are respectively less than \(0.417\)
and greater than \(0.051\). The single-block lift in
Proposition~\ref{lower} cannot fit the interval for \(k-1\) digits.
\end{proof}

The corollary gives no numerical threshold in \(k\).
The finite obstruction \eqref{oplower} can be evaluated separately.
For example, at \(n=128\) it gives
\(113335.79<L_{16}(n,n)<113335.80\).
Indeed, set \(F_j=\prod_{i=0}^{j-1}\kappa_i\). Pairing consecutive
ball volumes gives
\[
 F_{2h}=\frac{2^{h^2}\pi^{h(h-1)}}{\prod_{i=1}^h(2i-1)!},
 \qquad
 L_{16}(n,n)^{n^2}
 =\frac{15^{3n^2} F_n^2}{\kappa_n^{2n} F_{2n}} .
\]
Substituting \(103993/33102<\pi<104348/33215\) and clearing
denominators proves the displayed interval. Four digits have
half-span only \(65535/2\), giving an unconditional obstruction
at these ranks. The asymptotic upper bound does not decide
the five-digit question at \(n=128\).

\section{Further questions}\label{sec:questions}

The two constants in \eqref{square} arise from distinct operations
on the core. Volume comparison uses
\(V_{n,n}^{-1/n^2}\sim 2e^{-1/4}\sqrt{\g n}\).
The conditional choice of rows uses
\(\sqrt{v_n}\,\rho(\one)\sim2\sqrt{\g n}\).
Theorem~\ref{best} quantifies the cost of the latter procedure
when a fixed diagonal second moment is required for every translate.
It leaves open whether a smaller bound follows by controlling only
the translates reached by the earlier rows, or by choosing several
rows jointly.

A second question is whether the single block and the maximum
over profiles have the same leading term for squares.
Example~\ref{sparse} shows how much an individual profile can save.
Finally, Proposition~\ref{radix} reduces all diverging moduli to
one continuous problem with a uniformly small relative error.
For a fixed modulus even the possible dependence of the leading
coefficient on \(M\) remains to be determined.

\section*{Use of artificial intelligence}
OpenAI's Codex was used extensively to develop the mathematical
arguments and write the manuscript. Its contributions include the
operator volume comparison in Section~\ref{sec:modulus}, the
cyclic permutation and covering arguments in Section~\ref{sec:tri},
the moment correction in Section~\ref{sec:dual}, and the proofs
of the quantitative lifting, optimality and digit bounds in
Sections~\ref{sec:rows}--\ref{sec:digits}. It was also used for
literature searches and numerical checks. The proofs have not been
formally verified.

\end{document}